\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Wild polynomial coordinates over every field in dimension three and higher},
 pdfauthor={Sayed Barez},pdfsubject={Automorphisms of affine space},
 pdfkeywords={wild coordinates, polynomial automorphisms, Nagata automorphism, tame generators, additive actions}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ini}{\operatorname{in}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\TA}{\operatorname{TA}}
\newcommand{\bU}{\boldsymbol U}
\newcommand{\bu}{\boldsymbol u}
\newcommand{\BB}{\mathcal B}
\newcommand{\PP}{\mathcal P}
\newcommand{\Rtil}{\widetilde R}
\newcommand{\Gtil}{\widetilde G}
\newcommand{\key}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\title{\LARGE Wild polynomial coordinates over every field\\[3pt]
in dimension three and higher}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For every field \(k\) and every \(n\ge3\), we construct a polynomial in \(n\) variables that
belongs to a coordinate system but to no tame coordinate system. The examples remain wild over
every field extension. In three variables we prove that each moved component of the Nagata
automorphism is wild in every characteristic. We pass commuting coordinate translations to an
associated graded ring and use their common invariants to obstruct a tame completion. In higher
dimensions we use a Frobenius action in positive characteristic and the binary cubic and affine
cylinders in characteristic zero. We compute the index of the tame subgroup, construct wild
involutions, and prove stable tameness of the examples. We also give a tame factorization of a
previously proposed four-variable example.
\end{abstract}

\section{Introduction}

Let \(k^{[n]}=k[x_1,\ldots,x_n]\) and let \(\TA_n(k)\) be the subgroup
of \(\Aut_k(k^{[n]})\) generated by affine automorphisms and elementary changes
\[
 x_i\longmapsto x_i+P(x_1,\ldots,\widehat{x_i},\ldots,x_n),
 \qquad x_j\longmapsto x_j\quad(j\ne i).
\]
An ordered tuple of \(n\) polynomial generators is a \emph{coordinate system}.
It is tame if it is obtained from the standard system by these changes.
A \emph{wild coordinate} is a member of a coordinate system that appears
in no tame system. Thus one wild coordinate obstructs every tame completion,
including completions in which all the other coordinates have been changed.
For finite fields we work in the polynomial ring throughout.

\begin{thm}\label{thm:all}
For every field \(k\) and every \(n\ge3\), there is a wild coordinate of
\(k^{[n]}\) which stays wild over every extension of \(k\). In fact there
is an algebraic action of \(\Ga\) on \(\A^n_k\) such that each nonzero
parameter gives an automorphism with a wild coordinate. Moreover,
\begin{equation}\label{eq:index}
        [\Aut_k(k^{[n]}):\TA_n(k)]=\max\{\aleph_0,|k|\}.
\end{equation}
\end{thm}

The threshold is sharp. Every automorphism in one variable is affine,
and the Jung--van der Kulk theorem gives tameness in two variables over
every field \cite[p.~1]{Kuroda}. In three variables put
\[
 u=xz-y^2,\qquad N_h=(x,\ y+xh,\ z+2yh+xh^2),\qquad h\in k[x,u].
\]
Theorem~\ref{thm:nagata} proves that both moved coordinates are wild as soon
as \(h\) depends on \(u\). In particular the conclusion applies when
\(\operatorname{char} k\in\{2,3,5\}\). The proof uses all coefficients of
an additive action, so it also applies when the differential at the identity
vanishes.

\subsection{Context}
Shestakov and Umirbaev \cite{SU} proved wildness of the Nagata automorphism
in characteristic zero. Umirbaev and Yu \cite{UY} established the strong
Nagata conjecture about its individual coordinates. Huarcaya and Palacios
\cite[Corollary~1]{HP} give a sufficient condition for wildness of automorphisms
in the generalized family in characteristic zero. Kuroda
\cite[pp.~1--2]{Kuroda} proves wildness of the Nagata automorphism in
characteristic at least seven and records the tame generators problem
in dimension at least four.

Adjoining a fixed variable changes the problem. Smith's commutator
construction \cite{Smith} makes the Nagata example tame after one such
extension. In Proposition~\ref{prop:polar} of Section~\ref{sec:factor}
we show that in characteristic zero
even a multiplier depending polynomially on the extra variables gives a
tame Nagata map. In particular we give an explicit tame decomposition
of the map in \cite[Theorem~3.11]{KS} and the family proposed immediately
after it. For the higher-dimensional wild coordinates we change the
underlying additive action.

\subsection{Structure of the argument}
All four cases use the filtrations of Section~\ref{sec:action}. Given
a hypothetical completion, translate
one coordinate and fix the others. The induced action on the associated
graded ring fixes the initial forms of the unchanged coordinates. We find a
property of a full coordinate system which is forced by one chosen member,
is preserved under every elementary change, and fails for the standard system.
The proof includes the case in which the elementary change replaces the
only member witnessing the property.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\hline
Variables & Characteristic & Main construction\\ \hline
\(3\)& arbitrary & Quadratic cone, Section~\ref{sec:nagata}\\
\(n\ge4\)& positive & Frobenius action, Section~\ref{sec:frob}\\
\(4\)& zero & Binary cubic, Section~\ref{sec:four}\\
\(n\ge5\)& zero & Affine cylinders, Sections~\ref{sec:cylinder}--\ref{sec:high}\\ \hline
\end{tabular}
\end{center}

In the last case the cylinder presentations come from the cancellation
constructions of OpenAI \cite{OAI} and Chitayat \cite{Ch}. We include the
proof of the graded rigidity property in Section~\ref{sec:rings}.
In characteristic zero we use the infinitesimal form of the filtration
argument developed in Section~\ref{sec:initial}. The proof of
Theorem~\ref{thm:all} concludes in Section~\ref{sec:index}, where Corollary~\ref{cor:inv}
gives an involution with a wild coordinate in every case.
Section~\ref{sec:stable} treats stabilization.

\section{Commuting actions on the associated graded ring}\label{sec:action}
We use the homogenization of additive actions, as in the filtration
theorem of Derksen, Hadas and Makar-Limanov recalled in
\cite[Theorem~2.4]{GS}. We give the argument for ordered degree groups,
including the commutation assertion that we need below. All action
parameters are indeterminates.

A \emph{degree} on a \(k\)-domain \(B\) takes nonzero elements to a totally ordered abelian group,
is additive on products, is zero on nonzero scalars and satisfies \(d(f+g)\le\max(d(f),d(g))\),
with \(d(0)=-\infty\). Write \(\ini(f)\) for the initial form in \(\gr_d B\). We say that a finite
set of generators gives \emph{exact representatives} if every nonzero \(f\) has a polynomial
expression in these generators whose monomials have weights at most \(d(f)\), using their actual
degrees as weights.

Explicitly, writing \(B_{\le d}\) and \(B_{<d}\) for the two filtration
spaces, the degree-\(d\) summand is \(B_{\le d}/B_{<d}\).
We always use a finite set giving exact representatives.

 An additive action is a \(k\)-algebra homomorphism $\alpha_T:B\to B[T]$ with $\alpha_0=\mathrm{id}$ and $\alpha_S\alpha_T=\alpha_{S+T}$, where parameters are fixed. Write $\alpha_T(f)=\sum_{j\ge0}\alpha_j(f)T^j$. The degree in $T$ adds on nonzero products. Consequently if an action fixes a nonzero product it fixes each factor. If $f\ne0$ divides $\alpha_T(f)$ in $B[T]$, it is fixed. Indeed the inverse $\alpha_{-T}$ has the same divisibility, so the multiplier is a polynomial unit with constant term 1.

\begin{lemma}\label{lem:commute}
Every nontrivial additive action on $B$ induces a nontrivial additive action on $\gr_d B$ fixing
the initial forms of its invariants. The coefficient of \(T^j\) in the induced action is
homogeneous of shift $j\sigma$ for a fixed $\sigma$ in the divisible hull of the degree group. Two
commuting actions yield commuting induced actions, even if their shifts differ.
\end{lemma}
\begin{proof}
For the finite generating set giving exact representatives define
\[
       \sigma=\max_{v,j>0,\ \alpha_j(v)\ne0}
                     \frac{d(\alpha_j(v))-d(v)}j ,
\]
where $v$ runs through the generators. The set is finite and nonempty. Here the divisible hull of a
totally ordered
abelian group \(\Gamma\) is \(\Gamma\otimes_\Z\mathbb Q\), ordered by clearing
positive denominators. On any monomial the product rule gives $d(\alpha_j(f))\le d(f)+j\sigma$.
Exact representatives give the same bound on all $f$. Enlarge the degree group to its divisible
hull, assigning zero graded pieces at missing degrees. On a class of degree $\delta$ send
$\alpha_j(f)$ to its class in degree $\delta+j\sigma$. This is well-defined on representatives.
Summation against $T^j$ is finite on each element and multiplicative by the product rule.

If linear operators have shifts bounded by $a,b$, the map of their composite in shift $a+b$ is the
composite of the two graded maps. Indeed any drop at the first step stays a strict drop after the
second. Thus the relations
\[
           \alpha_i\alpha_j=\binom{i+j}{i}\alpha_{i+j}
\]
pass to the associated graded ring, as do $\alpha_i\beta_j=\beta_j\alpha_i$ for a commuting action
$\beta$. An attaining generator gives nontriviality, and fixed elements have fixed initial forms.
\end{proof}

In an ordered coordinate system, the translation of \(f_i\) is the additive
action sending \(f_i\) to \(f_i+T\) and fixing the other generators.
All these translations commute. If a change replaces \(f_i\) by
\(f_i+P(f_1,\ldots,\widehat{f_i},\ldots,f_n)\), its translation is
the same action before and after the change. We compose automorphisms as
ring maps, with the right factor acting first.

\section{The strong Nagata statement over every field}\label{sec:nagata}
Put $R=k[x,y,z]$ and $u=xz-y^2$. For any $h\in k[x,u]$ consider
\[
          N_h=(x,\ y+xh,\ z+2yh+xh^2).
\]
It fixes $x,u$, and $N_hN_g=N_{h+g}$. These are polynomial identities over $\Z$ and so hold also in
characteristic two.

\begin{thm}\label{thm:nagata}
If $h\notin k[x]$, both $y+xh$ and $z+2yh+xh^2$ are wild coordinates. If $h\in k[x]$, the
automorphism is triangular. Every $N_h$ becomes tame after adjoining one fixed variable.
\end{thm}

Taking $(x_1,x_2,x_3)=(-z,y,x)$ and $h=-u$ gives Nagata's automorphism in the sign convention of
\cite{Kuroda}. The conclusion excludes every tame completion of either component separately.

\subsection{A quadratic cone with two boundary faces}
Choose an irrational number $2<\lambda<4$. In $R$ every element has a unique normal expression as a
linear combination of
\[
              x^a y^\epsilon z^c u^m,\qquad
              a,c,m\ge0,\quad \epsilon=0,1.
\]
Indeed the relation $y^2=xz-u$ is monic in $y$ over $k[x,z,u]$. Give such a monomial the triple
$(m,i,j)$ with $i=2c+\epsilon$, $j=2a+\epsilon$. Assign it degree
\[
                    (4m+\lambda i,\ i+j)
\]
in lexicographic order. Use the largest degree of a term for a nonzero polynomial.

Degrees distinguish all normal monomials by irrationality and parity. In multiplication the only
necessary reduction replaces $y^2$ by $xz-u$. The first summand retains the formal degree and the
second has smaller degree because $2\lambda>4$. Thus the degree is multiplicative in the additive
convention. The normal expressions are exact representatives on $x,y,z,u$. The leading monomials
identify the associated graded ring with
\[
        \BB=k[X,Y,Z,U]/(XZ-Y^2)
           =k[c_0^2,b c_0,b^2,U]\subset k[b,c_0,U],
\]
respectively. In that realization the initial form of a normal monomial is $U^m b^i c_0^j$. Every
homogeneous piece has dimension at most one.

\subsection{The two actions must choose the same face}
Call a polynomial positive if its initial monomial has $m>0$. Suppose a nontrivial graded action as
in Lemma~\ref{lem:commute} fixes the initial form of a positive polynomial. It fixes $U$ by
factorial closedness. Each coefficient of order $l$ in the parameter has a shift $l(d_0,e,f)$ on
the triple $(m,i,j)$, for fixed rational numbers $d_0,e,f$. Indeed the degree map on triples
extends to an injection on rational triples, and the slope is a rational multiple of a difference
of their degrees.

If $e,f\ge0$, every coefficient of the image of $X$ is divisible by $X$ in $\BB$. Its
$c_0$-exponent is at least two and removing two preserves parity. Likewise the image of $Z$ is
divisible by $Z$. Both $X,Z$ are fixed. Then $Y$ is fixed by the relation and factorial closedness,
contrary to nontriviality.

If both \(e\) and \(f\) are negative then both \(X\) and \(Z\) are fixed,
which again gives a trivial action. If $e<0$ the action fixes $X$ and $U$, hence moves both $Z$ and
$Y$ by the relation. A term of positive parameter order \(l\) in the image of \(Y\) has
\(b\)-exponent \(1+le\). This is a nonnegative integer less than one,
hence zero. The \(c_0\)-exponent \(1+lf\) must then be even. Thus \(f\ne0\),
and \(f>0\) by the preceding exclusion. The fixed homogeneous monomials are exactly those with
$i=0$. Indeed the square of $U^m b^i c_0^j$ is $U^{2m}Z^iX^j$. The symmetric case $f<0$ gives $e>0$
and precisely the face $j=0$.

\begin{lemma}\label{lem:faces}
If two nontrivial homogeneous additive actions on \(\BB\) commute and
each fixes a positive monomial, they fix the same face.
\end{lemma}
\begin{proof} If one fixes the face $i=0$, it fixes $X$. Therefore every coefficient of the image
of $X$ under the other action is invariant under the first. But an action fixing the face $j=0$
moves $X$ and has $e>0$. A nonzero higher coefficient is homogeneous with $i>0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nagata}]
Consider a coordinate system with a positive member $F$. Translation in either of the other two
generators fixes $F$. The two translations commute, so by Lemmas~\ref{lem:commute}
and~\ref{lem:faces} their leading actions are nontrivial and fix the same face. Each of the three
initial forms lies on that face, since each generator is fixed by at least one of these
translations. This choice of face is independent of the positive member chosen, since any two such
members are fixed together by the translation in the third generator.

\key{Persistence under elementary changes.}
The property of having a positive member with selected face $i=0$ persists under tame changes. If
an elementary change leaves some positive member untouched, the translation in the changed
generator is literally unchanged as an action on $R$. It fixes the retained positive member and
still selects the same face.

Otherwise the changed generator was the unique positive one. The two others have $m=i=0$, hence
initial forms proportional to positive powers of $X$ since every nonscalar has degree strictly
above $(0,0)$. Every polynomial in them has first degree at most zero. Adding it cannot alter the
initial form of the positive member, and either unchanged generator forces the face $i=0$.
Permutations and nonzero scalar rescalings preserve the property. These transformations and
elementary additions generate the tame changes, and their inverses have the same form.

The standard system has no positive member. Now let $l=\deg_u h>0$ and let $r$ be the $x$-degree of
the coefficient of $u^l$. Write $\gamma$ for the leading scalar of that coefficient. The initial
forms of the two changed coordinates are
\[
             \gamma X^{r+1}U^l,\qquad
             \gamma^2 X^{2r+1}U^{2l}.
\]
Indeed $4l>\lambda$, and $8l>\max(2\lambda,4l+\lambda)$. Each is positive and belongs to only the
face $i=0$ of the two faces. Consequently any coordinate system containing either of them as the
initial form of a member is excluded from the tame class. This proves both wildness assertions.

With one further variable $v$, let $T_h$ translate $v$ by $h$. Then $T_h N_v T_h^{-1}N_{-v}=N_h$ as
ring automorphisms fixing $v$ on the right. Here \(T_h\) is elementary and \(N_{\pm v}\) is
triangular in the
order \(x,v,y,z\). Indeed \(N_v\) fixes \(h\), so conjugating \(N_v\) by
\(T_h\) replaces the parameter by \(v+h\) while fixing \(v\).
\end{proof}

\section{Nagata maps with an extra parameter}\label{sec:factor}

We now allow a multiplier to depend on the extra variable itself.
For ease of comparison with \cite[pp.~11--12]{KS}, use coordinates
\(X,Y,Z,t,\boldsymbol s\), where \(\boldsymbol s\) is a possibly empty
list of extra variables. Set \(q=XZ+Y^2\). For
\(H\in k[Z,\boldsymbol s,q,t]\) put
\[
 M_H=(X-2YH-ZH^2,\ Y+ZH,\ Z,\ t,\boldsymbol s).
\]
These are the preceding maps after a linear change of coordinates.
Each \(M_H\) fixes \(q,Z,t,\boldsymbol s\), and
\(M_H M_K=M_{H+K}\). Let \(S_c\) fix all variables except \(t\),
which it sends to \(t+cq\). Here \(c\in k\).

\begin{prop}\label{prop:polar}
If \(\operatorname{char}k=0\), every \(M_H\) is tame in the indicated
variables. Over any field of characteristic different from two,
\(M_{Aqt}\) is tame for every \(A\in k[Z,\boldsymbol s]\).
\end{prop}
\begin{proof}
For \(P\in k[Z,\boldsymbol s,t]\), the map \(M_{P(t)}\) is triangular,
in the order \(Z,\boldsymbol s,t,Y,X\). Direct substitution gives
\begin{equation}\label{eq:trans}
       S_c M_{P(t)} S_c^{-1}=M_{P(t+cq)} .
\end{equation}
In particular the following factorization takes place in the original
ring, using only triangular and elementary maps.
\begin{equation}\label{eq:polar}
 M_{Aqt}=
   \big(S_1 M_{At^2/4} S_1^{-1}\big)
   \big(S_{-1} M_{-At^2/4} S_{-1}^{-1}\big).
\end{equation}
Indeed the two parameters sum to \(A((t+q)^2-(t-q)^2)/4=Aqt\).

For the full statement in characteristic zero, decompose \(H\) into
homogeneous pieces in \(t,q\) over \(k[Z,\boldsymbol s]\). In degree
\(d\) choose \(d+1\) distinct scalars \(c_i\in k\). The powers
\((t+c_iq)^d\) form a basis, since the coefficient determinant is a
Vandermonde determinant times \(\prod_{j=0}^d\binom dj\ne0\).
Apply \eqref{eq:trans} to each summand and use addition of parameters.
\end{proof}

Taking \(A=1\) in \eqref{eq:polar} gives the automorphism called
\(\phi\) in \cite[Theorem~3.11]{KS}. Thus its asserted wildness is false.
Taking \(A=\prod_i s_i\) gives the proposed higher-dimensional family on
the same page, in every dimension at least four. This factorization uses \(t\) as a fourth variable in the original
coordinate system.

\subsection{A check on the Jacobian trace criterion}
We record a separate issue with the proposed trace test in \cite{KS}.
Over a field of characteristic zero take the point maps
\(A_0=(x+y^2,y)\), \(B_0=(x,y+x^2)\), and put
\(F_0=A_0^{-1}\circ B_0\circ A_0\). Writing \(u=x+y^2\), one finds
\[
    F_0^j=(x-2jyu^2-j^2u^4,\ y+ju^2),
    \qquad \operatorname{tr} JF_0=2-4u^3 .
\]
This tame map satisfies the cubic finite-difference identity on its
coordinate vector and has nonconstant Jacobian trace. The quadratic
coefficient in \(j\) is nonzero, so the minimal order of the relation
on that vector is three.

There is also a distinction between an identity on generators and an
operator identity on the entire ring. In the notation of
\eqref{eq:polar}, \((M_{qt}-1)^3(Y^3)=6(Zqt)^3\ne0\) for the pullback
operator. Even if one imposes a cubic minimal polynomial on the full
operator, the tame conjugate by \(A_0\) of \((y,-x-y)\) has order three
and Jacobian trace \(-2(u+y)-2y-1\). Its minimal polynomial is
\(T^3-1\), as one sees on the conjugate of the span of \(1,x,y\).
All these trace examples extend to additional fixed variables by
adding a constant to the trace.
In particular the factorization \eqref{eq:polar} settles the example
independently of how the trace test is interpreted.

\section{A Frobenius construction in dimensions at least four}\label{sec:frob}

Let \(k\) be any field of characteristic \(p>0\), \(m\ge0\), \(R=k[x,y,z,t,u_1,\ldots,u_m]\), and
\(a=\prod_{\ell=1}^{m}u_\ell\) (the empty product is one). Put
\[
 U=y^p-x^p z,\quad V=ay^{p+1}-xt,\quad
 W=\frac{V^p-a^pU^{p+1}}{x^p}.
\]
Expanding the numerator gives
\begin{equation}\label{eq:frobexp}
 W=a^p\left(y^{p^2}z+x^{p^2-p}y^p z^p-x^{p^2}z^{p+1}\right)-t^p .
\end{equation}
In particular \eqref{eq:frobexp} gives \(W\bmod x=a^p y^{p^2}z-t^p\). Consider the additive action \(\rho_s\) fixing
\(x,\boldsymbol u\) and acting by
\[
 y\mapsto y+xs,\qquad z\mapsto z+s^p,\qquad
 t\mapsto t+a\,\frac{(y+xs)^{p+1}-y^{p+1}}x.
\]
The quotient equals \(y^p s+x^{p-1}ys^p+x^p s^{p+1}\). Substitution gives the group law and shows
that \(U,V,W\) are invariant.

\begin{thm}\label{thm:frob}
For each nonconstant \(h\in k[W]\) the coordinate \(y+xh\) of the
automorphism \(\rho_h\) is wild. The automorphism becomes tame upon adjoining a single fixed
variable.
\end{thm}

\subsection{The invariant ring and a purely inseparable extension}
The fixed ring is
\[
 G=k[x,\boldsymbol u,U,V,W]
   \simeq k[X,\boldsymbol u,U,V,W]/(X^pW-V^p+a^p U^{p+1}).
\]
After inverting \(x\), \(x^{\pm1},\boldsymbol u,U,V,y/x\) are Laurent-polynomial coordinates, with
\(y/x\) translated by \(s\), proving the localized assertion. The presented ring injects in its
localization since \(X\) is coprime to the relation. Modulo \(X\) its map into \(R/(x)\) is still
injective. Indeed \(U=y^p,\ V=ay^{p+1}\) there and the powers of \(V\) below \(p\) give different
exponents of \(y\) modulo \(p\). The remaining image \(a^p y^{p^2}z-t^p\) is transcendental over
\(k(y,\boldsymbol u)\). We may thus cancel all denominator powers of \(x\). The hypersurface \(G\)
is normal by the hypersurface criterion, since its singular set \(X=V=Ua=0\) has codimension two.
All these arguments survive extension of the ground field.

\begin{lemma}\label{lem:frobrig}
Every additive action on \(G\) fixing \(W\) is trivial.
This assertion holds after any field extension of \(k\).
\end{lemma}
\begin{proof}
It suffices to prove the assertion for an arbitrary ground field of
characteristic \(p\). Localize over \(K=k(W)\) and adjoin \(\alpha\) with \(\alpha^p=W\). Here
\(W\) is transcendental over \(k\), and \(W\) has order one at the
origin of the \(W\)-line. Hence \(K(\alpha)/K\) has degree \(p\). In the resulting algebra put
\(T=V-\alpha x\), so \(T^p=a^p U^{p+1}\). The normalization is \(K(\alpha)[r,\boldsymbol u,x]\),
where
\[
 U=r^p,\qquad T=ar^{p+1}.
\]
The new equation defines a domain since \(a^p U^{p+1}\) has \(U\)-order
\(p+1\) in \(K(\alpha)(\boldsymbol u,x,U)\). The element \(r=T/(aU)\)
is integral with \(r^p=U\). Thus the indicated polynomial ring is normal,
integral over the given ring, and has the same fraction field. Over an algebraic closure of \(K(\alpha)\), the hypersurface
\(T^p=a^p U^{p+1}\) has singular locus \(T=aU=0\) by the Jacobian
criterion. Its inverse image in the normalization is \(ra=0\). Every additive action lifts to the
normalization. This follows by extending the parameterized action automorphism of the polynomial
ring in the parameter to its integral closure, since polynomial extension commutes with
normalization.
The inverse lift and the action law follow from uniqueness on the fraction field. Over an algebraic
closure each of the finitely many irreducible hyperplanes in \(ra=0\) is preserved by
connectedness, and so its linear equation is fixed. Indeed the multiplier is an invertible
polynomial in the coordinates and the parameter, equal to one at zero. Thus \(r,\boldsymbol u\),
and hence \(T,U\), are fixed. The identity \(\rho'_s(V)-V=\alpha(\rho'_s(x)-x)\) for the lifted
action \(\rho'\) forces both differences to vanish, because both differences come from the original
algebra over \(K\).
Indeed, for that algebra \(C\) the tensor product \(C[s]\otimes_K K(\alpha)\)
is free over \(C[s]\) with basis \(1,\alpha,\ldots,\alpha^{p-1}\).
This proves the assertion after localization and hence on \(G\).
\end{proof}

\subsection{A finite graded algebra}
Grade \(R\) by the integer weights \((-1,0,p,1,\boldsymbol 0)\) on \(x,y,z,t,\boldsymbol u\).
Denote this grading by \(\nu\). Then \(U,V,W\) have weights \(0,0,p\) and the action preserves the
grading if \(s\) has weight one. Choose an irrational \(1<\lambda<p\). For a homogeneous \(f\ne0\)
write \(\rho_s(f)=\sum_{j=0}^i f_js^j\), \(f_i\ne0\). Use
\[
 d(f)=\nu(f)+(\lambda-1)i,\qquad
 \operatorname{in}(f)=f_i b^i.
\]
Here \(b\) is an indeterminate, \(f_i\in G\) by the action law, and \(d(f)=\nu(f_i)+\lambda i\). On
sums of different \(\nu\)-weights take the maximal degree. Irrationality makes its weight unique,
and \(\lambda>1\) ensures that a drop in orbit degree within one weight lowers the filtration.
Multiplication of top coefficients verifies multiplicativity. The associated graded algebra
\(\mathcal B\) thus satisfies
\[
 G[b^p]\subseteq\mathcal B\subseteq G[b],\qquad xb\in\mathcal B,
\]
using the initial forms of \(z\) and \(y\). In particular \(\mathcal B\) is a finite
\(G[b^p]\)-module, as a submodule of a finite module over a Noetherian ring. Choose finite
homogeneous algebra generators and homogeneous lifts. They give exact representatives. In fact for
a \(\nu\)-homogeneous element subtract a polynomial in the lifts matching its initial form. Use
monomials of the same degree, so they have the original \(\nu\)-weight and orbit degree by
irrationality. The remainder is zero or has smaller orbit degree, giving termination. This
construction extends to sums of different weights. The normalization of \(\mathcal B\) is \(G[b]\),
since \(b\) is integral and belongs to the fraction field.

\begin{proof}[Proof of Theorem~\ref{thm:frob}]
Any two members of a coordinate system are fixed by a common nontrivial additive action. By
Lemma~\ref{lem:commute} its leading action on \(\mathcal B\) fixes both initial forms, and extends
to the normalization \(G[b]\). In fact the following argument needs no homogeneity of that
extension. If it fixes a product \(g b^i\) with \(i>0\), it fixes \(b\), by additivity of orbit
degree on products. If it also fixes a product with a homogeneous coefficient in \(G\) of positive
\(\nu\), it fixes \(W\), since that coefficient is divisible by \(W\). Localizing to \(k(b)\) would
give a nontrivial additive action on \(G\otimes_k k(b)\) fixing \(W\), contrary to
Lemma~\ref{lem:frobrig} over that field. The same argument covers two conditions on a single
member.

Thus if one member has an initial coefficient of positive \(\nu\), every member has initial
\(b\)-exponent zero. The existence of a member with such a positive coefficient survives every
elementary change. When that member is unique and replaced, the other members have degree at most
zero, so the initial form of the replaced member is unchanged. Permutations and nonzero scalar
rescalings preserve the property as well.

In the standard system the initial forms of \(x,y,z,t,\boldsymbol u\) are \(x,xb,b^p,a x^p
b^{p+1},\boldsymbol u\). Their coefficient weights are nonpositive. But \(y+xh\), for \(h\) of
degree \(l>0\) in \(W\), has initial form a nonzero multiple of \(xW^l\) because
\(pl-1>\lambda-1\). This proves wildness. Finally in the extension by a variable \(v\) let \(T_h\)
translate \(v\) by \(h\). Then \(T_h\rho_v T_h^{-1}\rho_{-v}=\rho_h\) with \(v\) fixed on the
right. The two translations are elementary and both \(\rho_v\) and \(\rho_{-v}\)
are triangular
in the order \(x,\boldsymbol u,v,y,z,t\).
\end{proof}

\section{Characteristic zero and locally nilpotent derivations}\label{sec:initial}

From here through Section~\ref{sec:high}, \(k\) has characteristic zero. We give the
constructions in detail because adjoining variables can make a wild
automorphism tame.
\begin{thm}\label{thm:main}
For every \(n\ge4\), \(k^{[n]}\) has a wild coordinate. There is an algebraic action of \(\Ga\) on
\(\A^n_k\) for which every nonidentity parameter gives an automorphism with a wild component. In
particular
\[
 [\Aut_k(k^{[n]}):\TA_n(k)]=|k|.
\]
For \(n\ge5\) there is also a wild, nonlinearizable involution.
\end{thm}

The index assertion follows once the additive action is constructed. The group of its \(k\)-points
intersects the tame subgroup trivially, and the whole automorphism group has cardinality at most
\(|k|\).

For \(n=4\) we give a proof based on the four-dimensional irreducible representation of
\(\mathfrak{sl}_2\). For \(n\ge5\) we use the constructions in \cite{OAI,Ch} and supply the graded
rigidity argument for the special family needed here. The separation argument of
Section~\ref{sec:cylinder} is independent of how such a cylinder is constructed.

\begin{lemma}\label{lem:lead}
Suppose \(B\) has exact representatives. A nonzero locally nilpotent derivation \(P\) of \(B\)
induces a nonzero homogeneous locally nilpotent derivation of \(\gr_d B\) annihilating \(\ini(f)\)
whenever \(Pf=0\) and \(f\ne0\).
\end{lemma}
\begin{proof}
Take the largest shift \(s=d(Pv)-d(v)\) among the indicated generators with \(Pv\ne0\). The Leibniz
rule on exact representatives gives \(d(Pf)\le d(f)+s\). The induced map of shift \(s\) is a
derivation, nonzero on a generator attaining the maximum. Its \(j\)-th iterate on the class of
\(f\) of degree \(d(f)\) is the class of \(P^jf\) in degree \(d(f)+js\). This proves both
assertions, including for nondiscrete ordered groups.
\end{proof}

For a locally nilpotent derivation \(P\), write \(\ord_P f=\max\{j:P^jf\ne0\}\) on nonzero
elements. This order is additive on products by Leibniz's formula and characteristic zero. In
particular \(\ker P\) is factorially closed, and \(f\mid Pf\) implies \(Pf=0\).

We will use the following observation repeatedly. For any \(n-1\) members of \emph{any} coordinate
system of \(k^{[n]}\), a single nonzero locally nilpotent derivation kills every polynomial in
those members. Take differentiation in the remaining generator. Consequently the
initial forms of the entire subalgebra on the chosen generators are killed
by one and the same homogeneous derivation.

\section{Four variables}\label{sec:four}

Write \(R=k[x,y,z,t]\). Consider
\begin{align*}
 D&=x\partial_y+2y\partial_z+3z\partial_t,\\
 U&=xz-y^2,\qquad V=x^2t-3xyz+2y^3,\\
 W&=x^2t^2-6xyzt+4y^3t+4xz^3-3y^2z^2.
\end{align*}
The derivation \(D\) comes from translation of the argument of the binary
cubic \(xX^3+3yX^2Y+3zXY^2+tY^3\), via \(X\mapsto X+sY\).
In particular \(D\) is locally nilpotent, \(DU=DV=0\) and \(x^2W=V^2+4U^3\). Thus \(DW=0\).

\begin{thm}\label{thm:four}
For every nonconstant \(h\in k[W]\), \(y+xh\) is a wild coordinate. An automorphism containing it is
\[
 \exp(hD)=(x,\ y+xh,\ z+2yh+xh^2,\ t+3zh+3yh^2+xh^3).
\]
\end{thm}

\subsection{The kernel and its rigidity}

We have
\[
 G=\ker D=k[x,U,V,W]\simeq k[X,U,V,W]/(X^2W-V^2-4U^3).
\]
Indeed after inverting \(x\), \(x^{\pm1},U,V,y/x\) give Laurent-polynomial coordinates and
\(D(y/x)=1\). The displayed presentation injects in this localization, since \(X\) is coprime to
its relation. The reduction modulo \(X\) injects into \(k[y,z,t]\) by
\[
 U\longmapsto-y^2,\quad V\longmapsto2y^3,\quad W\longmapsto y^2(4yt-3z^2).
\]
For the first two generators reduce modulo the cusp relation to degree at most one in \(V\) and
compare even and odd powers of \(y\). The last image is transcendental over \(k(y)\). Consequently
a numerator in the presented algebra divisible by \(x\) in \(R\) is already divisible there. This
removes all denominator powers of \(x\).

Give \(G\) the grading \(\nu\) with weights \((-1,0,0,2)\) on \(x,U,V,W\). Every homogeneous
element of positive degree is divisible by \(W\).

\begin{lemma}\label{lem:rigid}
No nonzero locally nilpotent derivation of \(G\) kills \(W\).
\end{lemma}
\begin{proof}
Otherwise localize to \(K=k(W)\) and pass to the highest homogeneous component of the derivation
for weights \(3,2,3\) on \(x,U,V\). This component is defined over \(K\) and is nonzero and locally
nilpotent by Lemma~\ref{lem:lead} for this grading. Over \(\overline K\) set \(P=\sqrt W x+V,\ Q=\sqrt
W x-V\), so \(PQ=4U^3\).

The homogeneous derivation has a nonconstant homogeneous invariant. In fact a nonzero locally
nilpotent derivation on a surface has kernel of transcendence degree one. Indeed, for a nonzero
locally nilpotent derivation \(\partial\), choose
\(g\) with \(\partial g\ne0\) and \(\partial^2g=0\). After inverting
\(\partial g\), the element \(g/\partial g\) is a slice. Successive
subtraction of its leading powers exhibits the localized algebra as a
polynomial ring over the localized kernel. Homogeneous components of an invariant are invariant.

Under \(P=B^3,\ Q=4C^3,\ U=BC\), the surface ring identifies with the invariants under
\((B,C)\mapsto(\zeta B,\zeta^{-1} C)\), for a primitive cube root of unity \(\zeta\). This follows
by inspecting monomials. A homogeneous invariant of the derivation becomes a binary form. Linear
factors other than \(B,C\) come in triples with products proportional to \(P-\gamma Q\),
\(\gamma\ne0\). The remaining monomial is invariant under the cube roots and hence a scalar times a
product of \(P,Q,U\).

By factorial closedness, one of \(P,Q,U,P-\gamma Q\) must be killed. Killing \(U\) forces both
\(P,Q\) invariant. Killing one of \(P,Q\) also forces both to be invariant. Indeed \(W\)
has odd order at zero in \(K=k(W)\), and the automorphism of \(K(\sqrt W)\)
switching the sign of \(\sqrt W\) sends \(P\) to \(-Q\) and \(Q\) to
\(-P\). The derivation is defined over \(K\). This would make the derivation zero. In the last case
a general fiber has equation \(4U^3=Q(\gamma Q+a)\), \(a\ne0\). Its smooth projective model has
genus one by the degree-three map to the \(Q\)-line totally ramified at two simple roots and
infinity. A nonconstant additive orbit in a general fiber would give a nonconstant map from a
rational curve to that model, a contradiction.
\end{proof}

\subsection{The two exponents of an initial form}

Use ordinary degree \(N\) and the diagonal derivation \(H\) of weights \((3,1,-1,-3)\) on
\(x,y,z,t\). On \(G\) the \(H\)-weights of \(x,U,V,W\) are \(3,2,3,0\). Write \(G_r\) for the part
of \(H\)-weight \(r\). Thus \(G_0=k[W]\), \(G_r=0\) for \(r<0\) and \(\nu=(N-r)/2\) on
bihomogeneous elements.

For nonzero \(f\) of ordinary degree \(N\) and \(H\)-weight \(q\), homogeneous in both, set
\[
 i=\ord_D f,\qquad a=D^if/i!,\qquad r=q+2i.
\]
Then \(a\in G_r\), of the same ordinary degree \(N\). We claim that \(i\le r\) and every
bihomogeneous \(a\in G_r\) occurs at each \(0\le i\le r\).

To see this let \(M=3y\partial_x+2z\partial_y+t\partial_z\). The identities
\[
 [D,M]=H,\quad [H,M]=-2M,\quad [H,D]=2D
\]
give \(DM^ja=j(r-j+1)M^{j-1}a\) for \(a\in G_r\). In particular \(M^{r+1}a=0\), since it is killed
by \(D\) and has negative weight. For \(j\le r\), \(D^j M^ja/j!\) is a nonzero scalar multiple of
\(a\) when \(a\ne0\).

The vectors \(M^ja\) span each ordinary degree. Over \(\mathbb Q\) make monomials orthogonal with
squared norm \(\alpha!\prod s_i^{\alpha_i}\) at exponent \(\alpha\), where \(s=(1,1/3,1/3,1)\).
Then \(D,M\) are adjoint. Each ordinary degree is the sum of the kernel of \(D\) and the image of
\(M\), and iteration terminates by nilpotence of \(M\) there. This spanning property extends to
\(k\). In a fixed \(N,q\) component combine all terms with the same \(j\). The highest remaining
\(j\) gives the order \(i\), proving the claim.

Choose an irrational number \(1<\lambda<2\). For such an \(f\) assign the degree pair
\begin{equation}\label{eq:order}
 \left(\frac{N-r}{2}+\lambda i,\ r\right)
 =\left(\frac{N-q}{2}+(\lambda-1)i,\ q+2i\right)
\end{equation}
in lexicographic order, and the initial form \(a b^i c^{r-i}\) in two auxiliary variables \(b,c\).
For a general \(f\) take the maximum over its nonzero \(N,H\) components. Irrationality and the
second coordinate recover \(N,q,i\), so distinct components never tie. Within one component,
decreasing \(D\)-order strictly lowers the pair since \(\lambda>1\). These observations give the
sum inequality. Multiplicativity and multiplication of the indicated initial forms follow from
Leibniz's formula at the highest nonzero derivative.

The string calculation therefore gives the full associated graded ring
\begin{equation}\label{eq:B}
 \BB=\bigoplus_{i,j\ge0}G_{i+j}b^ic^j\subset G[b,c].
\end{equation}
Its grading is equivalently by the triple \((\nu,i,j)\), ordered by \((\nu+\lambda i,i+j)\).

The filtration has exact representatives. By \eqref{eq:B}, \(\BB\) is generated by \(a b^i c^{r-i}\) for
\(a=x,U,V,W\) of weight \(r\) and \(0\le i\le r\), by distributing the exponent \(i\) of a monomial
among its factors. Each generator has a bihomogeneous lift. For a bihomogeneous \(f\) subtract a
polynomial in those lifts matching its initial form, using only monomials of the same triple
degree. The difference is zero or has the same \(N,q\) with strictly smaller \(D\)-order. This
terminates. Summing the resulting representatives over the \(N,H\) components proves the assertion.
Lemma~\ref{lem:lead} consequently produces derivations homogeneous in all three degrees.

\subsection{The endpoints of the graded ring}

Call a homogeneous term \(a b^i c^j\) \emph{positive} if \(\nu(a)>0\).

\begin{lemma}\label{lem:ends}
Let \(\Theta\) be a nonzero trihomogeneous locally nilpotent derivation of \(\BB\) annihilating a
nonzero positive term. Then either every nonzero homogeneous invariant has \(i=0\), or every such
invariant has \(j=0\).
\end{lemma}
\begin{proof}
Write \(e,f\) for the shifts on the \(b,c\) exponents. Suppose \(e,f\ge0\). The ideals \(I_b,I_c\)
of terms with respectively positive \(b,c\) exponent are preserved by the additive action. The
rational function \(b/c\) is a regular unit off \(V(I_b)\cup V(I_c)\). In fact if \(a b^i
c^{r-i}\ne0\) at a point with \(r-i>0\), then \(a c^r\ne0\) there by
\[
 (a b^i c^{r-i})^r=(a b^r)^i(a c^r)^{r-i}.
\]
Thus \(b/c=(a b c^{r-1})/(a c^r)\) is regular there, and interchange gives regularity of its
inverse on the indicated open. Restricting this unit to the additive orbit of the generic point
over the fraction field makes it constant. Hence \(\Theta(b/c)=0\).

For \(a\in G_r\) write \(\Theta(a c^r)=\delta(a)b^e c^{r+f}\). This defines a derivation of \(G\)
shifting \(r\) by \(e+f\). Since \(b/c\) is killed, on every term \(a b^i c^j\), \(i+j=r\), the
result is \(\delta(a)b^{i+e}c^{j+f}\). Iteration shows that \(\delta\) is locally nilpotent, and
the same formula shows it is nonzero. For the positive invariant term, \(\delta(a)=0\). As \(W\)
divides \(a\), this contradicts Lemma~\ref{lem:rigid}.

If \(e<0\), then \(\Theta\) kills every \(a c^r\). Since \(a b^i c^{r-i}=(a c^r)(b/c)^i\),
\(\Theta\) must act nontrivially on \(b/c\), and its homogeneous invariants have \(i=0\). The case
\(f<0\) gives \(j=0\) by symmetry.
\end{proof}

\begin{lemma}\label{lem:pair}
For any two algebraically independent elements of \(R\), some polynomial in the pair has initial
form outside \(G_0=k[W]\).
\end{lemma}
\begin{proof}
If all such initial forms were in \(k[W]\), lift the three homogeneous elements \(x c^3,U c^2,x
b^3\) of \(\BB\) to \(R\). They are algebraically independent over \(k(W)\) in \(\BB\), since
\(x,U,W\) are independent in \(G\) and \(b,c\) are indeterminates. To see this independence
explicitly, a monomial with exponents
\(l,m,n\) gives \(x^{l+n}U^m b^{3n}c^{3l+2m}\), which recovers all
three exponents. The lifts are therefore algebraically independent
over the field generated by the pair. Indeed, clear denominators of a putative relation and take
terms of largest degree. The initial forms give a nonzero polynomial relation over \(k[W]\) among
those three elements. This would force the transcendence degree of \(R\) to be at least five.
\end{proof}

\subsection{Persistence under elementary changes}

Consider a coordinate system with at least one positive initial form. Each triple containing that
generator is annihilated by differentiation in the remaining generator. By Lemmas~\ref{lem:lead}
and~\ref{lem:ends}, all nonzero polynomials in that triple have initial forms at a common endpoint,
either \(i=0\) or \(j=0\). Any two such triples share a pair. By Lemma~\ref{lem:pair} some
polynomial in that pair has initial form outside the intersection of the endpoints. Thus the
endpoint is unique and the same for all triples containing the positive generator. If there are
several positive generators, a triple containing two shows that their choices agree.

Track the property that a system contains a positive initial form and has endpoint \(i=0\). If an
elementary change leaves a positive generator in place, the two systems share an unchanged triple
containing it, so the property persists. Otherwise the replaced generator was the unique positive
one. Each other generator has \(i=0\) and \(\nu\le0\). Therefore the first coordinate of
\eqref{eq:order} for any polynomial in the other three is nonpositive. The replaced generator has
strictly positive first coordinate. Its initial form is unchanged. Moreover a pair of unchanged
generators, together with either the original or the replacement, forms a triple of the kind just
considered. Lemma~\ref{lem:pair} ensures agreement of the endpoints again.

Permutations and nonzero rescalings preserve the property as well. These and elementary changes
generate all tame changes by Gaussian elimination, and their inverses have the same form.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
The standard generators have initial forms \(x c^3,x b c^2,x b^2 c,x b^3\), all with \(\nu=-1\). If
\(h\) has degree \(s\ge1\) in \(W\), then \(y+xh\) has initial form a nonzero scalar times \(xW^s
c^3\), since \(-1+2s>-1+\lambda\). It is positive with \(j>0\), forcing endpoint \(i=0\) in every
system containing it. No tame system can have that property. The displayed exponential gives the
required completion.
\end{proof}

Taking \(h=aW\), \(a\in k\), proves the additive assertion in dimension four. More generally the
group from \(h\in Wk[W]\) meets the tame subgroup trivially.

\section{A separation criterion for cylinders}\label{sec:cylinder}

Let \(A\) be a finitely generated domain with an integer degree \(\nu\) admitting exact
representatives. Suppose its graded ring \(G=\gr_\nu A\) satisfies
\begin{equation}\label{eq:positive}
\begin{gathered}
 \text{No nonzero homogeneous locally nilpotent derivation of \(G\) kills}\\
 \text{a nonzero homogeneous element of strictly positive degree.}
\end{gathered}
\end{equation}
Suppose \(A[w]\) is polynomial in \(n\ge3\) variables. For an irrational \(\lambda>0\), set
\[
 d\Big(\sum a_i w^i\Big)=\max_i(\nu(a_i)+\lambda i).
\]
The associated graded ring is \(G[B]\), with \(B=\ini(w)\). Exact representatives follow by taking
them coefficient by coefficient. Call an initial form \(aB^i\) positive if \(\deg_G a>0\).

\begin{prop}\label{prop:separate}
A coordinate system containing a generator with initial form involving \(B\) cannot be related by
tame changes to a system containing a positive initial form.
\end{prop}
\begin{proof}
First the two features cannot coexist in one system. A common nonzero locally nilpotent derivation
kills any two given generators, including the case of a single generator having both features. Its
initial derivation by Lemma~\ref{lem:lead} is homogeneous in the two degrees separately by
irrationality. If it kills \(G\), it is a nonzero multiple of \(\partial_B\) and kills no
homogeneous term involving \(B\). Otherwise its \(B\)-shift \(e\) is nonnegative. Its value on
\(B\) is divisible by \(B\), hence zero. It is therefore \(B^e\delta\), with \(\delta\) a nonzero
homogeneous locally nilpotent derivation of \(G\). Condition \eqref{eq:positive} prevents it from
killing the positive initial form.

Now start from a system containing a positive initial form. All its initial forms have
\(B\)-exponent zero. If an elementary change replaces the only positive generator, the others all
have \(d\le0\). Adding a polynomial in them to the positive generator cannot alter its initial
form. In every other elementary change a positive generator stays in place. This property also
survives permutations and nonzero scalar rescalings. Applying the argument to inverse changes
proves the assertion.
\end{proof}

\section{The rings in dimensions at least five}\label{sec:rings}

We give the construction and its necessary rigidity statement explicitly. The fourfold for \(n=5\)
is from \cite{OAI}. In arbitrary dimension we follow Chitayat's product example
\cite[Example~7.3]{Ch}. The two ingredients needed here are the rigidity property
\eqref{eq:positive} on the associated graded ring and control of one member of a polynomial
coordinate system on the cylinder.

Let \(m=n-4\ge1\). Set \(\PP=k[P,S,U_1,\ldots,U_m,F,J]\) and use
\begin{align*}
 \psi&=U_1\cdots U_m,\qquad \phi=\psi^3,\qquad X_0=S^2+\phi,\\
 X&=X_0+P^2F,\qquad Y=S+X(X-\phi),\qquad Z=SX+P^2J,\\
 H&=X^2F-(1+2SX)J-P^2J^2-PU_1,\qquad A=\PP/(H).
\end{align*}
Lowercase letters denote residue classes. Then
\begin{equation}\label{eq:xy}
 XY-Z(Z+1)=P^2(H+PU_1).
\end{equation}
After inverting \(P\), \(X,Y,Z,\bU\) are coordinates over \(k[P,P^{-1}]\). Solve for \(S\) from
\(Y\), then \(F,J\) from \(X,Z\). Since \(P\) is coprime to \(H\), \(A\) embeds in its localization
\[
 A[1/p]=k[p,p^{-1},x,y,z,u_2,\ldots,u_m],
 \qquad u_1=\frac{xy-z(z+1)}{p^3}.
\]

\subsection{Polynomial coordinates on the cylinder}

We spell out the isomorphism of \cite[Proposition~3.7]{Ch}. In the Laurent coordinates above put
\(\Delta=-P^2\partial_{U_1}\) fixing \(P,X,Y,Z,U_2,\ldots,U_m\). This locally nilpotent derivation
preserves \(\PP\). With \(\phi_1=\partial_{U_1}\phi\), one obtains
\[
 \Delta(S)=-P^2X\phi_1,\quad
 \Delta(F)=(1+2SX)\phi_1,\quad
 \Delta(J)=X^2\phi_1.
\]
By \eqref{eq:xy} we have \(\Delta(H)=P^3\). Extending \(\Delta\) by \(\Delta(w)=0\) gives an isomorphism
\[
 \Phi=\exp(w\Delta):\ A[w]\longrightarrow
 T=\PP[w]/(H+P^3w).
\]

In \(\PP\) make the determinant-one change
\[
 L=X_0^2 F-(1+2SX_0)J,\qquad M=(1-2SX_0)F+4S^2J .
\]
Over \(B_0=k[P,S,\bU,M]\) write
\[
 H(L)=L-PU_1+P^2Q(L)+P^4 F(L)^3,\qquad
 Q=2X_0F^2-2SFJ-J^2 .
\]
Put \(L_0=PU_1-P^2 Q(0)\). Then \(H(L_0)\in P^3 B_0\) and
\[
 H(L)-H(L_0)=(L-L_0)(1+P^2 C(L)),\qquad C\in B_0[L].
\]
The second factor is invertible modulo \(P^3\). Thus \(L-L_0\in P^3 T\) and \(V=(L-L_0)/P^3\)
belongs to \(T\), since \(P\) is a nonzerodivisor by coprimality with the defining relation. Now
\[
 L=L_0+P^3 V,\qquad w=-H(L_0+P^3 V)/P^3\in B_0[V].
\]
As \(V\) is a polynomial variable after inverting \(P\), this proves \(T=B_0[V]\).
For our standard system in \(A[w]\) take
\begin{equation}\label{eq:coordinates}
 \boldsymbol\beta=\Phi^{-1}(U_1,P,S,U_2,\ldots,U_m,M,V),
 \qquad \beta_1=u_1+p^2w .
\end{equation}

\subsection{The degree and its graded presentation}

The weights of \(P,S,U_i,F,J\) are respectively \(-1,0,0,2,2\). Define \(\nu\) on nonzero elements
of \(A\) as the minimum weighted degree of a polynomial representative. We justify that this
minimum exists despite negative weights, following \cite[\S4]{Ch}.

Consider the domain
\[
 S_0=k[p,x,y,z,\bu]/(xy-z(z+1)-p^3u_1).
\]
It embeds in \(A\) and they agree after inverting \(p\), by \eqref{eq:xy} and the localization
description. Indeed the defining relation is coprime to \(p\). The ideal \(pS_0\) is prime with
quotient \(R_0=k[x,y,z,\bu]/(xy-z(z+1))\), a domain by primitiveness of the linear relation in
\(y\). The local ring at this prime is a discrete valuation ring since it is a one-dimensional
noetherian local domain with principal maximal ideal. The negative of its valuation on the common
fraction field is bounded above on the generators by the specified weights, using
\[
 s=y-x(x-\phi),\qquad p^2 f=x-s^2-\phi,\qquad p^2j=z-sx .
\]
It thus bounds the weighted degrees of representatives from below.

For a principal ideal in a polynomial ring with these weights, the ideal of initial forms is
generated by the initial form of its generator, by multiplicativity. Explicitly a form vanishes in
the associated graded quotient precisely when it can be cancelled by subtracting an element of the
ideal of that leading weight. Consequently
\begin{equation}\label{eq:graded}
 G=\gr_\nu A=\PP/(H_2),\qquad H_2=H+PU_1 .
\end{equation}
It is a domain, since \(P\nmid H_2\) and inverting \(P\) gives \(R_0[P,P^{-1}]\). Hence \(\nu\) is
multiplicative. The generator classes have exactly their assigned degrees since none belongs to
\((H_2)\), and we have exact representatives. We use the same lowercase letters for the initial
classes when working in \(G\). In the Laurent presentation
\begin{equation}\label{eq:modify}
 G=R_0[p,\ (x-s^2-\phi)/p^2,\ (z-sx)/p^2],\qquad s=y-x(x-\phi).
\end{equation}
This follows from the formulas above in both directions. The graded variety is smooth. Off \(p=0\)
use smoothness of \(R_0\), and at \(p=0\) the two partials in \(F,J\) reduce to
\(X_0^2,-(1+2SX_0)\), which have no common zero.

\subsection{Rigidity of the graded ring}

The next proof records the part of the cancellation argument that we use, in the notation of
\cite[Propositions~5.6, 5.9, 5.10, 6.3 and 7.9]{Ch}. In particular the graded statement uses the
argument of Proposition~6.3 starting with its pair of homogeneous witnesses. We include the details
to make the distinction from the ungraded assertion explicit.

\begin{prop}\label{prop:gr-rigid}
For the graded ring in \eqref{eq:graded}, no nonzero homogeneous locally nilpotent derivation kills
a nonzero homogeneous element of positive degree.
\end{prop}

\begin{proof}
It suffices to argue over an algebraic closure, since the presentation survives scalar extension
and nonzero derivations and elements remain nonzero.

\key{A line bundle.}
Set
\[
 \Rtil=k[a,b,c,d,\bu]/(ac-bd-1),\quad x=ab,\quad y=dc,\quad z=db .
\]
The resulting map from \(\Spec\Rtil\) to \(\Spec R_0\) is a line bundle with the zero section
removed. Indeed over \(z+1\ne0\) the invertible fiber coordinate is \(a\), with \(c=(z+1)/a,\ b=x/a,\ d=ay/(z+1)\).
Over \(z\ne0\) use \(d\), with \(b=z/d,\ c=y/d,\ a=xd/z\). On the overlap the change is linear. In
particular \(\Rtil\) is faithfully flat over \(R_0\). Give \(a,b,c,d,\bu\) the fiber weights
\(1,-1,-1,1,\boldsymbol0\).

Write \(h=x-\phi\) and \(v=a^2h-d^2=a^3b-a^2\psi^3-d^2\). In \(\Rtil\),
\[
 x-s^2-\phi=(c^2-b^2h)v,\qquad z-sx=b^2v.
\]
Both identities follow by substituting \(s=dc-abh\) and \(ac-bd=1\). The coefficients
\(c^2-b^2h,b^2\) generate the unit ideal since \(b,c\) do. By flatness and \eqref{eq:modify}, the
pullback of the punctured bundle to \(\Spec G\) has algebra
\[
 \Gtil=G\otimes_{R_0}\Rtil=\Rtil[p,V_0]\subset\Rtil[p,p^{-1}],
 \qquad V_0=v/p^2 .
\]
The original grading, called pole degree here, gives \(\Rtil,p,V_0\) weights \(0,-1,2\). The fiber
weights on \(p,V_0\) are \(0,2\).

\key{Lifting the additive action.}
Suppose \(\delta\) is a nonzero homogeneous locally nilpotent derivation on \(G\) killing a nonzero
homogeneous element of positive degree. Its additive action lifts to this line bundle by fiberwise
linear maps. To recall the argument, for a smooth affine variety \(Z\),
\(\Pic(Z)\to\Pic(Z\times\A^1)\) is an isomorphism. Indeed on divisor classes any prime divisor
dominating \(Z\) becomes principal over the generic point, by unique factorization on its affine
line. Subtracting this principal divisor leaves a vertical divisor. Each vertical prime divisor is
a product with a prime divisor of \(Z\) by dimension, and the zero section splits pullback.
Smoothness identifies divisor classes with the Picard group.

Apply this to \(Z=\Spec G\). The pullbacks of the line bundle by the action and by projection are
isomorphic, since they agree at the identity. Normalize the isomorphism to the identity there. The
normalized isomorphism is unique because \(G[t]^*=G^*\). The cocycle identity follows by the same
argument over \(G[t_1,t_2]\). Pole scaling acts trivially on \(R_0\), so it lifts naturally to the
pullback line bundle. Conjugation by this scaling rescales the original additive parameter
according to the degree of \(\delta\). Uniqueness gives the identical conjugation rule upstairs.
Restricting away from zero yields a nonzero locally nilpotent derivation \(D_0\) on \(\Gtil\) of
the same pole shift and fiber shift zero.

Every element of positive homogeneous pole degree in \(\Gtil\) is divisible by \(V_0\), the only
generator of positive pole degree. The given invariant stays nonzero upstairs, so \(D_0(V_0)=0\).

\key{Extraction.}
We obtain a nonzero locally nilpotent derivation \(E\) of \(\Rtil\) of nonpositive fiber shift with
\(E^2(v)=0\). To see this, let \(j\) be the pole shift of \(D_0\). The component of pole degree
\(l\) in \(\Gtil\) is
\[
 p^{-l}v^{\max(0,\lceil l/2\rceil)}\Rtil .
\]
If \(D_0(p)=0\), write \(D_0(r)=p^{-j}E(r)\) for \(r\in\Rtil\). Inverting \(p\) verifies by
iteration that \(E\) is locally nilpotent. It has fiber shift zero, kills \(v=p^2V_0\), and cannot
be zero.

If \(D_0(p)\ne0\), it is not divisible by \(p\). The component formula forces \(j=2l-1\) with
\(l\ge1\), since the only degrees not entirely divisible by \(p\) are even and nonnegative. Also
\(D_0^2(p)\) has odd degree \(2j-1\), hence is divisible by \(p\) and must vanish by the order
rule. Write
\[
 D_0(r)=pV_0^l E(r),\qquad r\in\Rtil .
\]
This defines a derivation on \(\Rtil\) of fiber shift \(-2l\). Whenever \(E(r)\ne0\), its
\(D_0\)-order is that of \(r\) minus two, proving local nilpotence. Differentiating \(v=p^2V_0\)
gives \(V_0^{l-1}E(v)=2D_0(p)\ne0\). The right side is invariant, so \(E(v)\) is invariant and
\(E^2(v)=0\).

\key{Rigidity on the auxiliary ring.}
Use another grading on \(\Rtil\), giving \(a,b,c,d\) weights \(0,-3m,0,3m\) and every \(u_i\)
weight two. Let \(E'\) be the top component of \(E\). The gradings commute, so \(E'\) still has
nonpositive fiber shift and it is nonzero and locally nilpotent. The highest component of \(v\) is
\(-N\) with \(N=d^2+a^2\psi^3\). Taking the top possible degree in the second iterate gives
\(E'^2(N)=0\).

Over \(\Frac\Rtil\), put \(a(q)=\exp(qE')a\), and similarly for \(d,\psi\). Then
\[
 d(q)^2+a(q)^2\psi(q)^3=N+qE'(N).
\]
If any of the three polynomials on the left is nonconstant, the two summands must have equal degree
\(2n_d=2n_a+3n_\psi\ge2\), with \(n\) denoting degree in \(q\). They are coprime since a common
root would be at least a double root of a nonzero polynomial of degree at most one. The polynomial
\(abc\) inequality gives \(2n_d\le n_d+n_a+n_\psi\). For completeness, for coprime \(A+B=C\) in one
variable with some term nonconstant, the nonzero Wronskian \(A'B-AB'\) is divisible by
\(ABC/\operatorname{rad}(ABC)\), by using each pair. Comparing degrees proves \(\deg
C\le\deg\operatorname{rad}(ABC)-1\), and cyclically the same bound for \(A,B\).

It follows that \(n_\psi=0\). The leading coefficients now make \(-\psi^3\) a square in
\(k(a,b,d,\bu)\), impossible by its odd order along \(u_1=0\). Thus \(E'\) kills \(a,d,\psi\) and
hence each \(u_i\). From \(ac-bd=1\) it follows that
\[
 E'(b)=a\omega,\qquad E'(c)=d\omega,\qquad
 \omega=cE'(b)-bE'(c)\ne0.
\]
Put \(C_0=k[a,d,\bu]\) and \(K_0=\Frac C_0\). Over \(K_0\) the derivation acts on \(K_0[b]\), so
\(E'(b)\in K_0\) by local nilpotence. Thus \(\omega\in K_0\cap\Rtil=C_0\). Indeed localize at \(a\)
and \(d\) separately, obtaining the polynomial rings \(C_0[1/a][b]\) and \(C_0[1/d][c]\), and
intersect their coefficient rings. But \(\omega\) has fiber weight the shift of \(E'\) minus two,
strictly negative, whereas \(C_0\) has no negative fiber weights. This contradiction proves the
proposition.
\end{proof}

\section{The higher-dimensional wild coordinates}\label{sec:high}

Use \eqref{eq:coordinates} to identify \(A[w]\) with a polynomial ring in \(n=m+4\) standard
variables. For \(\gamma,\epsilon\in k^\times\) consider the automorphism
\[
 \sigma_{\gamma,\epsilon}|_A=\mathrm{id},\qquad
 \sigma_{\gamma,\epsilon}(w)=\epsilon w+\gamma f^2 .
\]
Fix an irrational \(2<\lambda<4\) for Proposition~\ref{prop:separate}. In the first standard
generator \(\beta_1=u_1+p^2w\), the two terms have degrees zero and \(\lambda-2>0\). Thus its
initial form involves the cylinder variable. But in
\[
 \sigma_{\gamma,\epsilon}(\beta_1)=u_1+\epsilon p^2w+\gamma p^2f^2
\]
the last term has degree two, strictly greater than both other degrees. Its coefficient has
positive degree. Proposition~\ref{prop:gr-rigid} verifies the hypothesis of
Proposition~\ref{prop:separate}. The displayed coordinate is therefore wild. More explicitly, any
completion
containing it has a positive initial form. If this completion were tame
relative to \(\boldsymbol\beta\), the separation criterion would apply
to it and \(\boldsymbol\beta\), a contradiction.

For \(\epsilon=1\), allowing also \(\gamma=0\) gives the promised additive group. For
\(\epsilon=-1\) these are involutions, fixing the variety \(2w=\gamma f^2\) isomorphic to \(\Spec
A\). This variety is not affine space, as follows also directly from
Proposition~\ref{prop:gr-rigid}. Indeed if \(A\) were polynomial, at least one polynomial generator
would have strictly positive \(\nu\) since \(f\) does. Differentiation in a different generator and
Lemma~\ref{lem:lead} would violate that proposition. A linear involution has an affine space as
fixed locus. Thus these involutions are nonlinearizable. The argument works equally for an element of any finite order
greater than one represented by a root of unity \(\epsilon\) in \(k\). This completes
Theorem~\ref{thm:main}.\hfill\(\square\)

\section{The index of the tame subgroup and wild involutions}\label{sec:index}

We return to arbitrary fields.

\begin{proof}[Proof of Theorem~\ref{thm:all}]
In three variables use \(N_{cu}\), \(c\in k\). In positive characteristic
and dimension at least four use \(\rho_{cW}\) of Section~\ref{sec:frob}.
In characteristic zero use \(\exp(cWD)\) in four variables and
\(w\mapsto w+cf^2\) in Section~\ref{sec:high} for dimensions at least
five. These are algebraic actions, and for \(c\ne0\) each indicated
coordinate is wild. All the presentations and the obstructions apply
over every field extension with the very same coefficients. In particular
one may set \(c=1\) over the ground field and retain wildness under
arbitrary base change to a field.

For an infinite field, distinct parameters give distinct cosets of
\(\TA_n(k)\), since the quotient of two group elements obtained this way
uses the difference of their parameters. For a finite field use the
additive group of polynomials \(u k[u]\) in three variables and
\(W k[W]\) in higher dimensions. Every nonzero difference still gives a
wild element by Theorems~\ref{thm:nagata} and~\ref{thm:frob}. These
parameter sets are countably infinite. Counting \(n\)-tuples of polynomials
bounds the index from above by \(\max\{\aleph_0,|k|\}\), giving
\eqref{eq:index}.
\end{proof}

\begin{cor}\label{cor:inv}
For every field \(k\) and \(n\ge3\) there is an involution of \(k^{[n]}\)
having a wild coordinate. In characteristic zero and dimension at least
five, such an involution can be chosen nonlinearizable.
\end{cor}
\begin{proof}
In characteristic two take parameter one in the additive action.
In characteristic zero and dimension at least five use
\(\sigma_{1,-1}\) of Section~\ref{sec:high}. It remains to consider
three variables in characteristic different from two, four variables
in characteristic zero, and the Frobenius family in odd characteristic.

In each remaining case write \(A_c\) for the action used in the preceding
proof. There is a diagonal linear involution \(J\) with
\(J A_c J^{-1}=A_{-c}\). For \(N_{cu}\) negate \(y\). For the binary cubic
negate \(y,t\), so that \(D\) changes sign and \(W\) is fixed. For the
Frobenius family negate \(y,z\) and fix \(x,t,\bu\). In that case \(U\)
changes sign and \(V,W\) are fixed since \(p\) is odd. Substitution in
the formula for \(\rho_s\) gives the required identity. Hence \(A_1J\)
is an involution. Its \(y\)-coordinate differs from that of \(A_1\)
by a nonzero scalar and is therefore wild.
In these cases \(A_1J=A_{1/2}JA_{-1/2}\) is also linearizable.
For related linear shifts of the Nagata map see \cite{MP}.
\end{proof}

\section{Stable tameness of the examples}\label{sec:stable}

An automorphism is stably tame if it becomes tame after adjoining finitely many fixed variables.
Theorem~\ref{thm:nagata} and Section~\ref{sec:frob} give a
one-variable stabilization in three variables and in positive
characteristic, respectively. Since composition with a linear map
preserves stable tameness, it remains to treat the characteristic-zero
constructions in at least four variables. The cylinder case is
Proposition~\ref{prop:stable}.

Suppose now that \(k\) has characteristic zero. In dimension four a single additional variable
\(v\) suffices. Let \(T_h\) translate \(v\) by \(h\), fixing \(R\). Then
\[
 T_h\exp(vD)T_h^{-1}\exp(-vD)=\exp(hD)
\]
holds on \(R[v]\) with the right side fixing \(v\), since \(Dh=0\). Its factors are elementary or
triangular. This is the commutator construction of \cite{Smith}.

\begin{prop}\label{prop:stable}
Every \(\sigma_{\gamma,\epsilon}\) of Section~\ref{sec:high} becomes tame after adjoining finitely
many fixed variables.
\end{prop}
\begin{proof}
The system \eqref{eq:coordinates} includes \(p\), which the automorphism fixes. Work over the
regular ring \(k[p]\). By \cite[Theorem~4.12, preprint numbering]{BEW} it suffices to check stable
tameness over the residue field of every prime of \(k[p]\). We explain the coordinate changes on
each fiber, using \(\Phi\) to work with the polynomial variables in \(T\).

If the image of \(p\) in the residue field \(K\) is nonzero, change \(V\) to \(L=L_0+p^3V\), and
then \((L,M)\) to \((F,J)\). The latter invertible linear change has entries in \(K[S,\bU]\) and
determinant one. After adjoining a fixed variable this matrix becomes elementary by
\cite[Theorem~3.23]{BEW} applied over the field \(K\) (Suslin's theorem). Thus it becomes tame when
the coefficient variables are also included. Keeping \(\bU\) fixed, replace \(F\) by \(X\), then
\(S\) by \(Y\), then \(J\) by \(Z\). Each step adds a polynomial in the other current variables and
scales by a nonzero constant. Finally replace \(U_1\) by
\[
 w=\frac{U_1}{p^2}-\frac{XY-Z(Z+1)}{p^5},
\]
using \eqref{eq:xy} in \(T\). This too is tame. In the resulting coordinates
\(X,Y,Z,U_2,\ldots,U_m,w\), only \(w\) changes under the transported automorphism, since \(\Phi\)
fixes the other entries and \(f\) belongs to the localized algebra they generate over \(K\). The
change of \(w\) is affine in \(w\) with invertible scalar coefficient. This proves stable tameness
on the fiber, including the generic fiber.

At \(p=0\), in \(T\) the formula for \(H(L_0+P^3V)\) gives
\[
 w=-V-\left.(H(L_0)/P^3)\right|_{P=0}.
\]
The last term involves just \(S,\bU,M\), so changing \(V\) to \(w\) is tame. In \(A/(p)\) the
relation is \(L=0\), and \(s,\bu\) together with the class \(\bar M\) of \(M\) are polynomial
coordinates. Modulo \(p\) the exponential \(\Phi\) fixes \(s,\bu,w\) in the corresponding
coordinates and sends
\[
 \bar M\longmapsto M+\phi_1 w,
\]
since \((1-2SX_0)(1+2SX_0)+4S^2X_0^2=1\). Thus the comparison is tame. In \(s,\bu,\bar M,w\) the
only change is again in \(w\), so the closed fiber at zero is tame.

The residue field criterion gives stable tameness over \(k[p]\). It also gives stable tameness over
\(k\) upon including \(p\) as a variable. Indeed elementary changes over \(k[p]\) are elementary
over \(k\) with \(p\) fixed, and invertible matrices over the Euclidean ring \(k[p]\) are generated
by elementary matrices and constant rescalings.
\end{proof}

The index in Theorem~\ref{thm:all} concerns a fixed number of variables.
The stable factorizations above are compatible with that index, since
the tame subgroup changes when additional variables are available.

\end{document}